\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{hypothesis}[theorem]{Standing data}
\newcommand{\st}{\operatorname{st}}
\newcommand{\en}{\operatorname{en}}
\begin{document}
\title[The shapes of maximal degree $147$ with starting corner $(6,15)$]{The shapes of maximal degree $147$ with starting corner $(6,15)$\\ in the plane Jacobian problem}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID: 0009-0009-1526-1178}
\date{22 November 2026}
\begin{abstract}
In the list of Guccione, Guccione, Horruitiner and Valqui of the possible shapes of a
counterexample to the plane Jacobian conjecture with degrees at most $150$, the families $F_7$
and $F_8$ have starting corner $(6,15)$ and final corners $(7/3,4)$ and $(8/3,5)$; for degrees
at most $150$ they give the standard $(m,n)$-pairs with $(m,n)=(2,7)$ or $(7,2)$ (degrees
$42$ and $147$) and $(m,n)=(3,7)$ or $(7,3)$ (degrees $63$ and $147$). We show that no such pair
exists, the pair being normalised as in Corollary 5.21 of Guccione--Guccione--Valqui. The
left side of the Newton polygon is controlled by a lattice argument applied to translates of
the pair, after which the pair lies in an explicit polynomial ring with a weight coming from
the final corner. The top part of the system has three solutions for $F_8$, conjugate over a
cubic field, and one solution for $F_7$, over $\mathbb Q(\sqrt{-15})$. Over these fields the
remaining equations are solved by linear algebra layer by layer, and the compatibility
conditions, polynomials in six unknowns, generate the unit ideal; an explicit certificate
$1=\sum c_if_i$ is computed and checked exactly. The computation is reproduced by an ancillary
script (SymPy and python-flint). All statements are proved relative to the cited results.
Nothing in this note has been checked by a third party.
\end{abstract}
\maketitle

\section{Statement}
Throughout, $K$ is an algebraically closed field of characteristic zero, $L=K[x,y]$ and
$[P,Q]=P_xQ_y-P_yQ_x$. We use the notation of \cite{GGV1}: for a weight $(\rho,\sigma)$,
$v_{\rho,\sigma}$ is the weighted degree, $\ell_{\rho,\sigma}$ the leading form,
$\st_{\rho,\sigma}$ and $\en_{\rho,\sigma}$ its end points; $L^{(l)}=K[x^{\pm1/l},y]$.
\emph{Standard $(m,n)$-pairs}, their \emph{starting triple} and their \emph{regular corners}
are defined in \cite[Definitions 4.3, 6.2, 5.5]{GGV1}. Put $t:=xy^3$.

\begin{hypothesis}\label{data}
$(m,n)$ is one of $(2,7)$, $(7,2)$, $(3,7)$, $(7,3)$; $(P,Q)$ is a standard $(m,n)$-pair in $L$
with $[P,Q]=J\in K^\times$, $\deg P=21m$, $\deg Q=21n$, starting triple
$\bigl((6,15),(1,0),(3,-1)\bigr)$, and $(-1,1)<\operatorname{Succ}_P(1,0)<(-1,0)$ as in
\cite[Corollary 5.21(4)]{GGV1}. Thus:
\begin{enumerate}[label=(D\arabic*),leftmargin=3em]
\item the support of $P$ lies in $\{(i,j):3i-j\le 3m\}$, that of $Q$ in $\{3i-j\le 3n\}$, and
\[
\ell_{3,-1}(P)=\lambda_P\bigl(x\,h(t)\bigr)^m,\qquad \ell_{3,-1}(Q)=\lambda_Q\bigl(x\,h(t)\bigr)^n,
\qquad \lambda_P,\lambda_Q\in K^\times,
\]
with $h\in K[t]$ monic of degree $5$, $h(0)\ne0$
\cite[Proposition 6.1, Theorem 7.6(2), Remark 3.1]{GGV1}.
\end{enumerate}
Moreover $h$ has a root $c$ of multiplicity $k\in\{4,5\}$: for $k=5$ (family $F_8$),
$\{m,n\}=\{3,7\}$ and $h=(t-c)^5$; for $k=4$ (family $F_7$), $\{m,n\}=\{2,7\}$ and
$h=(t-c)^4(t-c')$ with $c'\ne c$.
\end{hypothesis}
\begin{theorem}\label{main}
There is no pair $(P,Q)$ as in Standing data~\ref{data}.
\end{theorem}
\begin{remark}\label{rshape}
A root of $h$ of multiplicity $k$ satisfies inequality (5.9) of
\cite[Proposition 5.18]{GGV1}, which here reads $km\ge\frac{m}{l}\frac{a\rho+bl\sigma}{\rho+\sigma}
=\frac{3m}{2}$ (with $l=1$, $(a,b)=(6,15)$, $(\rho,\sigma)=(3,-1)$), exactly when $k\ge2$, and
then generates the regular corner $(1,0)+k(1/3,1)$ of an $(m,n)$-pair in $L^{(3)}$
(Lemma~\ref{corner} below). The last condition of the standing data is the case of the corners
$(7/3,4)$ and $(8/3,5)$: these are the families $F_7$ and $F_8$ of \cite[Section 5]{GGV4},
listed in \cite[Section 6]{GGV4} with $(m,n)=(2,7)$ and $(3,7)$ (maximal degree $147$),
the cases $(7,2)$ and $(7,3)$ being obtained by swapping $m$ and $n$ as indicated there. Apart from the preprint recalled below, we found no exclusion of these shapes in the literature we searched; their novelty is not otherwise
verified. The preprint \cite{GGHV17} of the four authors discards all cases with
$\max\{\deg P,\deg Q\}\le150$ except $(75,125)$, using a formula for the intersection number of a
Jacobian pair; in the later version of that work \cite{GGHV19} only an inequality is obtained, and
the authors state that the infinite families cannot be discarded in this way. They treat in
\cite{GGHV22} the shapes of degree below $125$ and obtain
the bound $108$.
\end{remark}

Replacing $P(x,y),Q(x,y)$ by $P(cx,y),Q(cx,y)$ multiplies $J$ by $c$, keeps the standing data
and replaces $h(t)$ by $c^{-5}h(ct)$; \emph{we assume from now on that $c=1$}.

\begin{lemma}\label{Fel}
Let $F$ be the element of \cite[Theorem 2.6]{GGV1} for $P$ and the weight $(3,-1)$. Then
$F=xy\,f(t)$ with $f\in K[t]$ of degree $3$, so that $\en_{3,-1}(F)=(4,10)=\frac23(6,15)$. For
$F_7$, $c'$ is a root of $2u^2-5u+5$, and $H:=1/(1-c')$ is a root of $2H^2+H+2$.
\end{lemma}
\begin{proof}
$F\in L$ is $(3,-1)$-homogeneous with $v_{3,-1}(F)=3-1=2$ \cite[Theorem 2.6(1)]{GGV1}, so
$F=xy\,f(t)$ with $f\in K[t]$, and $[F,\ell_{3,-1}(P)]=\ell_{3,-1}(P)$. By
\cite[Theorem 2.6(3)]{GGV1}, $\en(F)=(1+d,1+3d)$, $d=\deg f$, is either $(1,1)$ or proportional
to $\en(P)=m(6,15)$; the second case gives $d=3$; in the first, $F=\mu xy$ and
$[xy,x^iy^j]=(j-i)x^iy^j$, while the monomials $x^{m+r}y^{3r}$ of $\ell(P)$ have the non-constant
values $2r-m$ of $j-i$, which is impossible. Solving $[xy\,f(t),\lambda_P(x h(t))^m]=
\lambda_P(xh(t))^m$ for $f$ of degree $3$ (ancillary script) gives a unique $f$ for $F_8$, and,
for $F_7$, a solution exactly when $c'\in\{0,1\}$ or $2c'^2-5c'+5=0$; here $c'\ne0$ as
$h(0)\ne0$ and $c'\ne1=c$.
\end{proof}

\section{The left side}
\begin{lemma}\label{slope32}
Let $R=x^2y^5+\gamma y^2$ with $\gamma\in K^\times$. There are no $i\in\mathbb N_0$ and no
$(-3,2)$-homogeneous $G\in L$ with $[G,R]=R^i$.
\end{lemma}
\begin{proof}
The substitution $x\mapsto\kappa x$, $\kappa^2=\gamma$, multiplies the bracket by $\kappa$ and
$R$ by $\gamma$; so we may assume $\gamma=1$, at the cost of a constant factor, which is
absorbed in $G$. Put $z:=x^{-2}y^{-3}$ and $r:=1+z$, so that $R=x^2y^5r(z)$. A
$(-3,2)$-homogeneous $G$ with $[G,R]=R^i$ has the value fixed by $i$ and can be written
$G=x^{2i-1}y^{5i-4}f(z)$ with $f=\sum_kf_kz^k$ a finite sum; its monomials
$x^{2i-1-2k}y^{5i-4-3k}$ have integral exponents, so $k\in\mathbb Z$. Since
$[x^Ay^B,x^Cy^D]=(AD-BC)x^{A+C-1}y^{B+D-1}$, applied term by term with $A=a-2k$, $B=b-3k$,
$C=2-2k'$, $D=5-3k'$, one has
\[
[x^ay^bf(z),\,x^2y^5r(z)]=x^{a+1}y^{b+4}\bigl((5a-2b)fr+(2b-3a)zfr'-4zf'r\bigr),
\]
so the equation reads $E:=3fr+(4i-5)zfr'-4zf'r=r^i$. If $k_0$ is the smallest index with
$f_{k_0}\ne0$, the coefficient of $z^{k_0}$ in $E$ is $(3-4k_0)f_{k_0}$, and that of $r^i$ is $0$
for $k_0<0$; hence $k_0\ge0$ and $f\in K[z]$. If $d=\deg f$, the coefficient of $z^{d+1}$ in $E$
is $(4i-2-4d)f_d\ne0$; so $d+1\le i$, that is, $d\le i-1$ and $i\ge1$. On the other hand, if
$f=r^jg$ with $0\le j<i$, then $E=r^j\bigl(3rg+(4i-5-4j)zg-4zrg'\bigr)$, and evaluating
$E/r^j=r^{i-j}$ at $z=-1$ gives $(4i-5-4j)g(-1)=0$, hence $g(-1)=0$ since $4(i-j)-5$ is odd. By
induction $r^i$ divides $f$, which contradicts $0\le\deg f\le i-1$.
\end{proof}

\begin{lemma}\label{left}
Put $v:=y^{-1}$ and $\tau:=xy^2-y^{-1}$, so that $L\subset K[v^{\pm1},\tau]$ ($x=\tau v^2+v^3$).
There are $\alpha,\beta\in K$ such that, with $g(T):=(T-\alpha)(T-\beta)$,
\[
Y_1:=\tau-\alpha,\qquad Y_2:=g(\tau)/v,
\]
both $P$ and $Q$ belong to the subring $K[v,Y_1,Y_2]$ of $K[v^{\pm1},\tau]$.
\end{lemma}
\begin{proof}
\emph{Step 1: the tool.} Apply the flip $\psi_1$ of \cite[Section 6]{GGV1} (as used in
\cite[Section 8]{GGV1}), so that the weight $(3,-1)$ becomes $(\rho_0,\sigma_0)=(-1,3)$, with
$\st_{\rho_0,\sigma_0}=m(15,6)$ and $\en_{\rho_0,\sigma_0}=m(0,1)$ for the flipped $P$, and
$\frac1m\st(P)=\frac1n\st(Q)=(15,6)$. Let $F$ be the element of \cite[Theorem 2.6]{GGV1} for
$(\rho_0,\sigma_0)$; then $v_{-1,3}(F)=2$. If $\st(F)=(1,1)$ then $\en(F)\ne(1,1)$, since $F$ is not a
monomial \cite[Remark 2.5]{GGV1}, so $\en(F)\sim\en(P)\sim(0,1)$ and $\en(F)=(0,2/3)$, which is
impossible; hence $\st(F)\sim(15,6)$, so $\st(F)=(10,4)=\frac23(15,6)$ (as in Lemma~\ref{Fel})
and $q=3$ in \cite[Corollary 7.4]{GGV1}. That corollary applies to the flipped pair (its
hypotheses hold with $(a/l,b)=(15,6)$, and $\rho_0+\sigma_0>0$), and to every pair obtained from it
by a translation of the second variable by a Laurent monomial in the first which leaves
$\ell_{\rho_0,\sigma_0}$ unchanged: such a pair lies in $L^{(1)}$, the degrees $v_{1,1}$, $v_{0,1}$
of the flipped pair are unchanged, and $\ell_{\rho_0,\sigma_0}$ is unchanged, so that the argument
above (with $(0,2/3)$ excluded in $L^{(1)}$) gives $\st(F)=(10,4)$ and $q=3$ for any element $F$ of
\cite[Theorem 2.6]{GGV1} attached to the translated pair. Back in the original variables, it yields: \emph{for the pair $(\tilde P,\tilde Q)$
obtained by a substitution $x\mapsto x+\zeta y^{-2}$, $\zeta\in K$ (which leaves
$\ell_{3,-1}$ unchanged, as $v_{3,-1}(y^{-2})=2<3$), and for every weight $(-\theta,1)$, $\theta>0$, at
which $\tilde P$ has an edge and such that the value of $\tilde P$ is positive at all weights
from $(3,-1)$ to $(-\theta,1)$, the edge form is a power $R^{3m}$ with $R$ a $(-\theta,1)$-homogeneous
element of $K[x,y^{\pm1}]$.} The polynomial $\tilde P$ lies in $K[x,y^{\pm1}]$, and so does $R$.

\emph{Step 2: the first edge.} The point $(6m,15m)=\en_{3,-1}(P)$ is the starting point of the
edge of $P$ at $\operatorname{Succ}_P(1,0)$: an edge with a direction strictly between $(3,-1)$
and $(1,1)$ starting at $(6m,15m)$ would end at a point with $v_{1,1}>21m=\deg P$
\cite[Remark 1.8]{GGV1}, and by the condition on $\operatorname{Succ}_P(1,0)$ there is no
direction of $P$ in $](1,0),(-1,1)]$; then \cite[Proposition 3.7]{GGV1} applies. Consider the
weights $(-\theta,1)$ with $\theta<5/2$; the value of $(6m,15m)$ there is $3m(5-2\theta)>0$. As long as
$(6m,15m)$ is the starting point of an edge of weight $(-\theta,1)$ with $\theta<5/2$, it is leading at
all weights from $(3,-1)$ to $(-\theta,1)$, where the value of $P$ is therefore positive, and by
Step~1 (with $\zeta=0$) the edge form is $R^{3m}$, where $R$ starts at $(2,5)$ and can only
contain the monomials $x^2y^5$, $xy^{5-\theta}$, $y^{5-2\theta}$, with integral exponents; and $\theta>1$ by
the condition on $\operatorname{Succ}_P(1,0)$. So $\theta\in\{3/2,2\}$. For $\theta=3/2$ one gets
$R=\mu(x^2y^5+\gamma y^2)$, $\gamma\ne0$, a polynomial which is not a proper power. By
\cite[Lemma 2.2]{GGV1}, applied with the weight $(-3,2)$, at which
$v(P)=12m\ne0$, there is $G_0\in K[P,Q]\subset L$ with $C:=[\ell(G_0),\ell(P)]\ne0$ and
$[C,\ell(P)]=0$; by \cite[Proposition 2.1(2b)]{GGV1} (with $v(P)>0$, the case
$C,\ell(P)\in K[x^{\pm1}]$ being excluded as $\ell(P)$ involves $y$), $C$ and $\ell(P)=\lambda
R^{3m}$ are proportional to non-negative powers of a common element of $L$ (the case where the
two values have opposite signs being the excluded one), which is a power of $R$, because
$R=y^2(x^2y^3+\gamma)$ with $x^2y^3+\gamma$ irreducible and $\gcd(2,1)=1$; so $C=\mu'R^e$; then $[\ell(G_0),R]=\mu''R^{e-3m+1}$, and multiplying $\ell(G_0)$ by a
power of $R$ and by a constant gives $G\in L$, $(-3,2)$-homogeneous, with $[G,R]=R^i$,
$i\ge0$, against Lemma~\ref{slope32}. Hence either no edge of weight $(-\theta,1)$ with $\theta<5/2$ starts
at $(6m,15m)$, and we put $\alpha=\beta=0$, or the first one has $\theta=2$ and its form is
$\lambda_P\bigl(y\,g(xy^2)\bigr)^{3m}$ with $g(T)=(T-\alpha)(T-\beta)$ monic of degree $2$, not of
the form $T^2$.

\emph{Step 3: a criterion.} Write $f\in K[v^{\pm1},\tau]$ as $\sum_e v^e\varphi_e(\tau)$. Since
$K[v,Y_1,Y_2]=\sum_{d\ge0}(g(\tau)/v)^d K[v,\tau]$, $f\in K[v,Y_1,Y_2]$ if and only if $g^d$
divides $\varphi_{-d}$ for every $d>0$, that is, if and only if for every root $\zeta$ of $g$, of
multiplicity $e_\zeta$, the monomial valuation $\mu_\zeta$ of $K[v^{\pm1},\tau-\zeta]$ with
$\mu_\zeta(v)=e_\zeta$, $\mu_\zeta(\tau-\zeta)=1$ satisfies $\mu_\zeta(f)\ge0$. Let $\tilde P,\tilde Q$
be obtained by $x\mapsto x+\zeta y^{-2}$, and $\tilde x:=x-\zeta y^{-2}$, so that
$\tau-\zeta=\tilde xy^2-y^{-1}$ and $P(x,y)=\tilde P(\tilde x,y)$. If $e_\zeta=2$, let $\nu$ be the
monomial valuation of $K[\tilde x,y^{\pm1}]$ with $\nu(\tilde x)=5$, $\nu(y)=-2$; then
$\nu(v)=2$, and $\tau-\zeta$ has $\nu$-value $1$ with initial form $\tilde xy^2$. If $e_\zeta=1$, let
$\nu(\tilde x)=3$, $\nu(y)=-1$; then $\nu(v)=1$, and $\tau-\zeta$ has $\nu$-value $1$ with initial
form $y^{-1}(\tilde xy^3-1)$. In both cases the initial forms of $v$ and $\tau-\zeta$ are
algebraically independent, so $\nu$ and $\mu_\zeta$ agree on $K[v^{\pm1},\tau]$. Hence
$\mu_\zeta(P)\ge0$ if and only if every monomial $\tilde x^iy^j$ of $\tilde P$ has $5i-2j\ge0$
(if $e_\zeta=2$), respectively $3i-j\ge0$ (if $e_\zeta=1$); likewise for $Q$.

\emph{Step 4: a double root.} Let $e_\zeta=2$ (this covers $\alpha=\beta=0$). The substitution is
$(-2,1)$-homogeneous, so $\ell_{-2,1}(\tilde P)=\lambda_P\tilde x^{6m}y^{15m}$, with
$(6m,15m)$ leading from $(3,-1)$ to $(-2,1)$. Suppose that an edge of $\tilde P$ of weight
$(-\theta,1)$ with $2<\theta<5/2$ starts at $(6m,15m)$, and take the first one. The value of
$(6m,15m)$ is positive at all weights from $(3,-1)$ to $(-\theta,1)$, so by Step~1 the edge form is
$R^{3m}$, with $R$ starting at $(2,5)$ and other monomials among $\tilde xy^{5-\theta}$,
$y^{5-2\theta}$, with integral exponents: $\theta\in\mathbb Z$ or $2\theta\in\mathbb Z$, which is impossible for
$2<\theta<5/2$. So $(6m,15m)$ is leading for all weights $(-\theta,1)$, $2\le \theta<5/2$
\cite[Proposition 3.7]{GGV1}, and by continuity for $\theta=5/2$: every monomial of $\tilde P$ has
$j-\frac52i\le0$.

\emph{Step 5: a simple root.} Let $e_\zeta=1$, and let $\zeta'$ be the other root. Then
$\ell_{-2,1}(\tilde P)=\lambda_Py^{3m}(\tilde xy^2)^{3m}(\tilde xy^2+\zeta-\zeta')^{3m}$, an edge from
$(6m,15m)$ to $(3m,9m)$. Suppose that an edge of $\tilde P$ of weight $(-\theta,1)$ with $2<\theta<3$
starts at $(3m,9m)$, and take the first one. The values at all weights from $(3,-1)$ to
$(-2,1)$ are positive (the point $(6m,15m)$), and from $(-2,1)$ to $(-\theta,1)$ the value of
$(3m,9m)$ is $3m(3-\theta)>0$; by Step~1 the edge form is $R^{3m}$, with $R$ starting at $(1,3)$ and
other monomials among $y^{3-\theta}$: $\theta\in\mathbb Z$, which is impossible. As in Step~4, every
monomial of $\tilde P$ has $j-3i\le0$.

\emph{Step 6: $Q$.} The point $(6n,15n)$ lies in the support of $\tilde Q$, since
$\ell_{3,-1}(\tilde Q)=\ell_{3,-1}(Q)$, and $v_{3,-1}(\tilde Q)=3n$. At a weight $(-\theta,1)$ with
$1<\theta<5/2$ the values of $\tilde P$ and $\tilde Q$ are therefore positive, and since
$\rho+\sigma=1-\theta<0$ while $[\tilde P,\tilde Q]=J$ has value $0$, the leading forms commute
\cite[Proposition 1.13]{GGV1}; by \cite[Proposition 2.1(2a)]{GGV1} some powers of them are
proportional. In Step~4, for $2\le\theta<5/2$, $\ell(\tilde P)$ is the monomial at $(6m,15m)$,
so $\ell(\tilde Q)$ is a monomial at a point $c(6,15)$ of the support of $\tilde Q$; comparing its
value with that of $(6n,15n)$ gives $c\ge n$, and $v_{3,-1}(\tilde Q)=3n$ gives $c\le n$. So
$j-\theta i\le3n(5-2\theta)$ on the support of $\tilde Q$, and letting $\theta$ tend to $5/2$ gives
$5i-2j\ge0$. In Step~5, at $(-2,1)$, $\ell(\tilde P)=\lambda_PR_0^{3m}$ with
$R_0:=\tilde xy^3(\tilde xy^2+\zeta-\zeta')$, which is not a proper power; so $\ell(\tilde Q)=
\mu R_0^{N}$, whose point of largest $\tilde x$-degree $N(2,5)$ has $(-2,1)$-value $N\ge3n$ (the
value of $(6n,15n)$) and $(3,-1)$-value $N\le3n$; hence $N=3n$, and $(3n,9n)=3n(1,3)$ lies in the
support of $\tilde Q$. For $2<\theta<3$, $\ell(\tilde P)$ is the monomial at $(3m,9m)$, so
$\ell(\tilde Q)$ is a monomial at a point $c(1,3)$ with $c\ge3n$ (compare with $(3n,9n)$) and
$c\le v_{-2,1}(\tilde Q)=3n$; so $j-\theta i\le3n(3-\theta)$ on the support of $\tilde Q$, and
letting $\theta$ tend to $3$ gives $3i-j\ge0$.

By Step~3, $\mu_\zeta(P)\ge0$ and $\mu_\zeta(Q)\ge0$ for every root $\zeta$ of $g$, and the lemma
follows.
\end{proof}

\section{The right side}
Write $X:=x^{1/3}$, so that $L^{(3)}=K[X^{\pm1},y]$. Put $W(X^i\eta^j):=7i-11j$ for $F_8$ and
$W(X^i\eta^j):=7i-12j$ for $F_7$.
\begin{lemma}\label{corner}
There is $\omega\in K$ with $\omega^3=1$ such that, with
\[
Y:=\eta+\omega X^{-1},\qquad P_1(X,\eta):=P\bigl(X^3,Y\bigr),\qquad Q_1(X,\eta):=Q\bigl(X^3,Y\bigr),
\]
every monomial of $P_1$ has $W\le m$ and every monomial of $Q_1$ has $W\le n$.
\end{lemma}
\begin{proof}
In $\tilde t:=x^{1/3}y$ one has $\ell_{3,-1}(P)=\lambda_Px^m\,h(\tilde t^3)^m$, so every root
$\omega$ of $\tilde t^3=1$ has multiplicity $km\ge\frac{3m}2$ (Remark~\ref{rshape}); moreover
$[\ell_{3,-1}(P),\ell_{3,-1}(Q)]=0$ by (D1), and $h(\tilde t^3)^m$ has at least three distinct
roots, so that the polynomial attached to $\ell_{3,-1}(P)$ has more than one factor. By
\cite[Proposition 5.18]{GGV1} the automorphism $\varphi(y)=y+\omega x^{-1/3}$ gives an
$(m,n)$-pair $(\varphi P,\varphi Q)$ in $L^{(3)}$ with a regular corner at
$A_1:=(1,0)+k(1/3,1)=\bigl((3+k)/3,k\bigr)$, of direction $(\rho',\sigma')<(3,-1)$. We follow this
corner by the method of the proof of \cite[Proposition 5.19]{GGV1}: Case III steps keep the point $A_1$ and
the ring $L^{(3)}$, since $\rho'\mid3$ \cite[Proposition 5.17]{GGV1}, and lower the direction, and
after finitely many steps Case I or Case II occurs. Case II is impossible at every step, because
\cite[Proposition 5.14(4)]{GGV1} requires $\gcd(3+k,k)>1$, while $\gcd(8,5)=\gcd(7,4)=1$. In
Case I, $v_{\rho,\sigma}(P_1)+v_{\rho,\sigma}(Q_1)=\rho+\sigma$ \cite[Proposition 1.13]{GGV1}, while
$\en(P_1)=mA_1=\frac mn\en(Q_1)$ \cite[Corollary 5.7(2)]{GGV1}. Hence
$(m+n)\bigl(\frac{3+k}3\rho+k\sigma\bigr)=\rho+\sigma$, which gives $(\rho,\sigma)=(21,-11)$,
$v(A_1)=1$ for $F_8$ ($m+n=10$, $k=5$), and $(\rho,\sigma)=(7,-4)$, $v(A_1)=1/3$ for $F_7$
($m+n=9$, $k=4$). A Case III direction would lie strictly between this direction, which is
determined by the point $A_1$, and $(3,-1)$; no direction $(\rho',\sigma')$ with
$\rho'\in\{1,3\}$ does (ancillary script). So Case I occurs for $(\varphi P,\varphi Q)$ itself, and
$v_{\rho,\sigma}(P_1)=m\,v(A_1)$, $v_{\rho,\sigma}(Q_1)=n\,v(A_1)$. Finally
$v_{21,-11}(x^{i/3}y^j)=7i-11j$ and $3v_{7,-4}(x^{i/3}y^j)=7i-12j$.
\end{proof}

\section{Common coordinates}
Let $\alpha,\beta$ be as in Lemma~\ref{left}, $\delta:=\alpha-\beta$, and put
\[
s:=xy^3-1-\alpha y,\qquad v=y^{-1},\qquad\text{so that}\quad x=(s+1)v^3+\alpha v^2,\quad
Y_1=sv,\quad Y_2=s(sv+\delta),
\]
and $Y_1^2+\delta Y_1=vY_2$. Every element of $K[v,Y_1,Y_2]$ is a unique combination of the
elements $v^iY_2^jY_1^\varepsilon$ ($i,j\ge0$, $\varepsilon\in\{0,1\}$); we index such an
element by its \emph{key} $(b,a):=(2j+\varepsilon,\,i+j+\varepsilon)$, so that the keys are the
pairs with $0\le b\le2a$, and we write it $e_{b,a}$. In $K[s,v]$,
\begin{equation}\label{tails}
e_{b,a}=\sum_{r=0}^{\lfloor b/2\rfloor}\binom{\lfloor b/2\rfloor}{r}\delta^r\,s^{b-r}v^{a-r},
\end{equation}
with leading term $s^bv^a$ (uniqueness follows). Let $W(b,a):=7a-4b$ for $F_8$ and
$W(b,a):=7a-5b$ for $F_7$, and $w_0:=W(1,1)$ ($3$, resp. $2$); the terms $r\ge1$ of
\eqref{tails} have $W(b-r,a-r)=W(b,a)-rw_0$.
\begin{lemma}\label{coord}
Write $P=\sum p_{b,a}e_{b,a}$, $Q=\sum q_{b,a}e_{b,a}$ (Lemma~\ref{left}). Then:
\begin{enumerate}[label=(\alph*)]
\item $p_{b,a}\ne0$ implies $a\le3m$ and $W(b,a)\le m$; $q_{b,a}\ne0$ implies $a\le3n$ and
$W(b,a)\le n$;
\item $\sum_bp_{b,3m}s^b=\lambda_P(s+1)^mh(s+1)^m$ and $\sum_bq_{b,3n}s^b=\lambda_Q(s+1)^nh(s+1)^n$;
\item $P_sQ_v-P_vQ_s=-J\,v$.
\end{enumerate}
\end{lemma}
\begin{proof}
(c) follows from $dx\wedge dy=-v\,ds\wedge dv$ (ancillary script).

(a), (b) for the weight $(3,-1)$: $v$ and $\tau=xy^2-y^{-1}=v(t-1)$ are $(3,-1)$-homogeneous of
value $1$, the leading forms of $Y_1$ and $Y_2$ are $\tau$ and $\tau^2v^{-1}$, so the leading
form of $e_{b,a}$ is $\tau^bv^{a-b}=(t-1)^bv^a$, of value $a$; these are linearly independent for
distinct keys. So $v_{3,-1}(P)$ is the largest $a$ with some $p_{b,a}\ne0$, which is $3m$ by (D1),
and $\ell_{3,-1}(P)=v^{3m}\sum_bp_{b,3m}(t-1)^b$. On the other hand
$\ell_{3,-1}(P)=\lambda_P\bigl(x\,h(t)\bigr)^m=\lambda_Pv^{3m}\bigl(t\,h(t)\bigr)^m$, as $x=tv^3$;
comparing the coefficients of $(t-1)^b$ gives (b), where the variable $s$ of (b) stands for $t-1$.

(a) for $W$: let $\mathcal A$ be the set of formal sums $\sum c_{ij}X^i\eta^j$ ($i\in\mathbb Z$,
$j\ge0$) such that, for every $r$, only finitely many terms have $W\ge r$; it is a ring
containing $K[X^{\pm1},\eta]$, on which the largest weight $W$ of the terms is additive. The
assignment $v\mapsto Y^{-1}$, $s\mapsto X^3Y^3-1-\alpha Y$ defines a ring morphism
$K[s,v^{\pm1}]\to\mathcal A$ which sends $P$ to $P_1$ and $Q$ to $Q_1$. With $u:=\omega^{-1}\eta X$,
$Y=\omega X^{-1}(1+u)$ is invertible, $v\mapsto\omega^{-1}X(1+u)^{-1}$ has leading term
$\omega^{-1}X$ of weight $7$, and $s\mapsto(1+u)^3-1-\alpha\omega X^{-1}(1+u)$ has leading term
$3u=3\omega^{-1}X\eta$, of weight $-4$ for $F_8$ and $-5$ for $F_7$ (ancillary script). So the
image of $e_{b,a}$ has leading term a non-zero multiple of $X^{a+b}\eta^b$, of weight $W(b,a)$,
and these monomials are distinct for distinct keys. Lemma~\ref{corner} gives (a).
\end{proof}

\section{The finite system}
Let $(U,V):=(P,Q)$ if $m<n$ and $(U,V):=(Q,P)$ if $m>n$; we write $(m_0,n_0):=(\min,\max)$, which is
$(3,7)$ for $F_8$ and $(2,7)$ for $F_7$. By Lemmas~\ref{left}--\ref{coord} the coefficients
$u_{b,a},\bar u_{b,a}$ of $U,V$ in the basis $(e_{b,a})$ and $\delta\in K$ satisfy:
\begin{enumerate}[label=(S\arabic*),leftmargin=3em]
\item $u_{b,a}\ne0$ only if $0\le b\le2a\le6m_0$ and $W(b,a)\le m_0$; $\bar u_{b,a}\ne0$ only if
$0\le b\le2a\le42$ and $W(b,a)\le7$;
\item $\sum_bu_{b,3m_0}s^b=\lambda_U(s+1)^{m_0}h(s+1)^{m_0}$,
$\sum_b\bar u_{b,21}s^b=\lambda_V(s+1)^7h(s+1)^7$, $\lambda_U\lambda_V\ne0$;
\item $U_sV_v-U_vV_s=-J'\,v$ with $J'\in K^\times$.
\end{enumerate}
For $m>n$ the bracket changes sign, which is absorbed in $J'$. Let
$w:=s^7v^4$ for $F_8$ and $w:=s^7v^5$ for $F_7$. The keys of weight $m_0$ in (S1) are $(1,1)$,
$(8,5)$, $(15,9)$ for $F_8$ and $(1,1)$, $(8,6)$ for $F_7$, and those of weight $7$ are
$(7l,1+4l)$, $0\le l\le5$, for $F_8$ and $(7l,1+5l)$, $0\le l\le4$, for $F_7$; so the parts of $U$
and $V$ of top weight are, in $K[s,v]$, $sv\,f(w)$ and $v\,g(w)$ with $\deg f\le2$, $\deg g\le5$
for $F_8$ and $\deg f\le1$, $\deg g\le4$ for $F_7$, and the part of weight $m_0+7-w_0$ of (S3) is
\begin{equation}\label{top}
\{sv\,f(w),\,v\,g(w)\}_{s,v}=-J'\,v .
\end{equation}

Let $E_8:=\mathbb Q(a)$ with $162a^3-162a^2+45a-4=0$ (an irreducible polynomial) and
$E_7:=\mathbb Q(H)$ with $2H^2+H+2=0$.

\begin{lemma}\label{normal}
If \textup{(S1)--(S3)} has a solution, then it has one with $u_{0,0}=\bar u_{0,0}=0$, with $\bar u_{k,k}=0$
for $1\le k\le3-\epsilon$, where $\epsilon=1$ for $F_8$ and $\epsilon=0$ for $F_7$, and with:
\begin{itemize}
\item for $F_8$: $\lambda_U=\lambda_V=1$, $f=a+w+w^2$,
\[
g=w^5+\tfrac73w^4+\tfrac{21a+14}9w^3+\tfrac{252a+14}{81}w^2+\tfrac{378a^2+126a-7}{243}w+
\tfrac{378a^2-84a+7}{729},\qquad J'=-\tfrac{882a^2-294a+28}{2187},
\]
where $a$ is the image of $a\in E_8$ under a field embedding $E_8\to K$;
\item for $F_7$: $\lambda_U(1-c')^2=\lambda_V(1-c')^7=1$, $H=1/(1-c')$ (a root of $2H^2+H+2$ by
Lemma~\ref{Fel}), $f=1+w$,
\[
g=w^4+\tfrac72w^3+\tfrac{35}8w^2+\tfrac{35}{16}w+\tfrac{35}{128},\qquad J'=-\tfrac{35}{128}.
\]
\end{itemize}
In particular, by (S2), $\sum_bu_{b,9}s^b=(s+1)^3s^{15}$ and $\sum_b\bar u_{b,21}s^b=(s+1)^7s^{35}$
for $F_8$, and $\sum_bu_{b,6}s^b=\bigl((1+s)(1+Hs)\bigr)^2s^8$ and
$\sum_b\bar u_{b,21}s^b=\bigl((1+s)(1+Hs)\bigr)^7s^{28}$ for $F_7$.
\end{lemma}
\begin{proof}
The system is preserved by: adding constants to $U$ and $V$; multiplying $U$, $V$ by non-zero
constants (which changes $\lambda_U,\lambda_V,J'$); the substitution $v\mapsto\kappa v$,
$\kappa\in K^\times$, followed by $\delta\mapsto\delta/\kappa$, under which $e_{b,a}$ becomes
$\kappa^ae_{b,a}$ by \eqref{tails}, so that (S1) is kept, $\lambda_U,\lambda_V$ are multiplied by
$\kappa^{3m_0}$, $\kappa^{21}$ and $J'$ by $\kappa^2$; and the replacement of $V$ by $V-\gamma U^k$,
$k\ge1$, discussed below. We first add constants to get $u_{0,0}=\bar u_{0,0}=0$ and use the multiplications to get the
stated values of $\lambda_U,\lambda_V$; the later steps keep $u_{0,0}=0$, and the constant of $V$ is
removed again at the end, which changes nothing else. Then the coefficient of $w^2$, resp. $w$, in $f$ (key $(15,9)$, resp. $(8,6)$)
and the leading coefficient of $g$ (key $(35,21)$, resp. $(28,21)$) equal $1$ by (S2), and the
substitution $v\mapsto\kappa v$ followed by the normalisation of $\lambda_U,\lambda_V$ replaces,
for $F_8$, $f=a_0+a_1w+w^2$ by
$a_0\kappa^{-8}+a_1\kappa^{-4}w+w^2$, and for $F_7$ it replaces $f=a_0+w$ by $a_0\kappa^{-5}+w$.
Equation \eqref{top} with $J'\ne0$ has the following solutions (ancillary script): for $F_8$,
none with $a_1=0$, and, for $a_1=1$, exactly three, with $a_0$ a root of
$162a^3-162a^2+45a-4$ and $g$, $J'$ as stated; for $F_7$, none with $a_0=0$, and, for $a_0=1$,
exactly the one stated. So, after a suitable $\kappa$, $f$, $g$ and $J'$ are as stated.

The keys of $U$ other than $(0,0)$ have $b\ge1$, since $W(0,a)=7a>m_0$ for $a\ge1$. Hence the
part of top weight of $U^k$ is $(sv\,f(w))^k$, which contains $s^kv^k$ with the coefficient
$f(0)^k\ne0$; the key $(k,k)$, of weight $kw_0=km_0$, is therefore present in $U^k$ with a
non-zero coefficient, while all keys of $U^k$ have weight at most $km_0$ and $a\le3m_0k$. For
$k\le3-\epsilon$ we have $km_0\le6<7$ and $3m_0k\le18<21$, so $V-\gamma U^k$ satisfies (S1)--(S3)
with the same top parts and the same $J'$. Subtracting successively suitable multiples of
$U^{3-\epsilon},\dots,U^2,U$ (the key $(k',k')$ does not occur in $U^k$ for $k'>k$, as its weight
$k'm_0$ exceeds $km_0$) gives $\bar u_{k,k}=0$ for $1\le k\le3-\epsilon$.
\end{proof}

\begin{proposition}\label{nosol}
For every field embedding $E_8\to K$, resp. $E_7\to K$, the system \textup{(S1)--(S3)} with the
normalisations of Lemma~\ref{normal} has no solution.
\end{proposition}
\begin{proof}[Proof (exact computation)]
It suffices to work over $E:=E_8$, resp. $E_7$, with $\delta$ as an indeterminate, and to show
that the polynomials obtained below generate the unit ideal of $E[\delta,z_0,\dots,z_4]$: applying
the embedding to a relation $1=\sum h_if_i$ gives the statement for it. Write the coefficient of
weight $7+m_0-w_0-k$ of (S3), $k=1,2,\dots$, in the monomials $s^bv^a$ of $K[s,v]$, the
coefficients $u_{b,a}$, $\bar u_{b,a}$ being taken from the top weight downwards and expanded by
\eqref{tails}. In the $k$-th coefficient the unknown coefficients of $U$ of weight $m_0-k$ and of
$V$ of weight $7-k$ occur linearly, multiplied by the known top parts, and all other terms involve
coefficients of higher weight, already expressed. Reducing each of these linear systems to
echelon form over $E$ (with $\delta$ and the previous free unknowns as parameters) expresses the
pivot unknowns through the others; the free unknowns are new parameters $z_j$, and the rows
without pivot give \emph{conditions}, polynomials in $\delta$ and the $z_j$ with coefficients in $E$,
which vanish on every solution. Carrying this out (ancillary script):
\begin{itemize}
\item for $F_8$, over the coefficients of weights $6,5,\dots,-11$ of (S3): five free unknowns,
the coefficients $\bar u_{32,19}$, $\bar u_{34,20}$, $\bar u_{31,18}$, $\bar u_{33,19}$, $\bar u_{35,20}$, and $16$
conditions; there are polynomials $h_i$ with coefficients in $E_8$ such that $1=\sum h_if_i$,
where $f_i$ runs over $10$ of these conditions and $\deg(h_if_i)\le11$;
\item for $F_7$, over the coefficients of weights $6,5,\dots,-23$: five free unknowns,
the coefficients $\bar u_{27,20}$, $\bar u_{26,19}$, $\bar u_{25,18}$, $\bar u_{28,20}$, $\bar u_{24,17}$, and $17$
conditions; there are $h_i$ with coefficients in $E_7$ with $1=\sum h_if_i$, where $f_i$ runs over
$8$ of these conditions and $\deg(h_if_i)\le14$.
\end{itemize}
The multipliers $h_i$ are obtained by solving a square linear system over $\mathbb Q$ (of size
$3480$, resp. $8200$, with coefficients of up to $3907$, resp. $466$, digits), and the identity
$\sum h_if_i=1$ is then checked by an independent exact expansion in $E[\delta,z_0,\dots,z_4]$.
\end{proof}
As a check of the procedure, the script applies the same elimination, for $F_8$ and $\delta=2$, to
a pair $(U,V)$ with the normalised top parts and randomly chosen lower coefficients, with the
right-hand side of (S3) replaced by its bracket: all the conditions then vanish at the chosen
values, and many of them no longer do so after the right-hand side is modified.

\begin{proof}[Proof of Theorem~\ref{main}]
A pair as in the standing data gives a solution of (S1)--(S3) by
Lemmas~\ref{Fel}--\ref{coord}, hence one as in Lemma~\ref{normal}, contradicting
Proposition~\ref{nosol}.
\end{proof}

\section{Scope}
\begin{itemize}[leftmargin=2em]
\item \textbf{Proved here, relative to the cited results:} the reduction of
Theorem~\ref{main} to Proposition~\ref{nosol} (Lemmas~\ref{Fel}--\ref{normal}). The inputs are
(D1), which rests on \cite[Proposition 6.1, Theorem 7.6(2), Remark 3.1]{GGV1}, and
\cite[Lemma 2.2, Theorem 2.6, Remarks 1.8, 2.5, Corollaries 5.7, 7.4, Propositions 1.13, 2.1,
3.7, 5.14, 5.17, 5.18, 6.1]{GGV1} and the method of the proof of \cite[Proposition 5.19]{GGV1},
as indicated; the substitutions $x\mapsto x+\zeta y^{-2}$ and $y\mapsto y+\omega x^{-1/3}$ have
Jacobian $1$. The condition on
$\operatorname{Succ}_P(1,0)$ in the standing data is the one of \cite[Corollary 5.21(4)]{GGV1},
which is established there for the standard pairs attached to a minimal counterexample; the
theorem is stated under this condition.
\item \textbf{Verified by exact computation:} Proposition~\ref{nosol}; the solutions of
\eqref{top} in Lemma~\ref{normal}; the element $F$ in Lemma~\ref{Fel}; the arithmetic of Lemma~\ref{corner}; the expansions in Lemma~\ref{coord}
(ancillary file \texttt{verify\_F7F8.py} in the folder \texttt{anc}, with its expected output;
SymPy and python-flint). The result depends on the correctness of these computations.
\item \textbf{Not claimed:} a statement on the plane Jacobian conjecture itself; on the other
shapes of maximal degree $147$ in \cite{GGV4}; a new bound on the degree of a counterexample. The
completeness of the list of \cite{GGV4} is not re-examined.
\item \cite[Corollary 7.4]{GGV1}, on which Lemma~\ref{left} rests, is stated in \cite{GGV1}
with the indication that its proof mimics that of Corollary 7.2, using
\cite[Proposition 7.3]{GGV1}, whose proof mimics that of Proposition 7.1; it is applied here to
Laurent translates, as in \cite[Section 8]{GGV1} and \cite{GGHV22}. The references \cite{GGV4}
and \cite{GGHV22} are cited in their arXiv versions.
\item The argument has been prepared by the author with AI assistance (Claude, Anthropic).
Nothing in this note has been checked by a third party; it has not been validated by
professionals.
\end{itemize}

\end{document}